\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Ocneanu's theorem on actions of amenable groups and Krieger's theorem on injective factors: short proofs with orbits of Polish groups},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}
\newcommand{\TT}{\mathbb T}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Int}{\operatorname{Int}}
\newcommand{\cInt}{\overline{\operatorname{Int}}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\vnt}{\mathbin{\overline{\otimes}}}
\newcommand{\III}{\mathrm{III}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cG}{\mathcal G}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}

\title{Ocneanu's theorem on actions of amenable groups\\ and Krieger's theorem on injective factors:\\ short proofs with orbits of Polish groups}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 30 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Ocneanu proved that a countable amenable group \(G\) has, up to cocycle conjugacy, only one action by outer automorphisms on the hyperfinite factor \(R\) of type \(\II_1\). We give a short proof. It treats actions, twisted actions and homomorphisms of \(G\) into \(\Out(R)\) at the same time, and it works for every factor \(M\) with separable predual: two twisted actions on \(M\) with the same 3-cocycle as defect are conjugate by a limit of inner automorphisms and a family of unitary elements, if they agree modulo limits of inner automorphisms and only the neutral element of \(G\) acts trivially on the central sequences. For \(R\) this contains the vanishing of the second cohomology and the classification of the injective homomorphisms into \(\Out(R)\) by their obstruction in \(H^3(G,\TT)\). These results are known by the work of Connes, Jones, Ocneanu, Masuda, Tomatsu and Nishihara; we have not found the proof in the literature.

A Polish group acts on the set of all twisted actions in question, and we show that it has only one orbit. By a theorem of Effros and Ancel only approximate statements are needed for this. They follow from a Rokhlin partition in the algebra of central sequences. A Gaussian construction gives a free action of \(G\) on an abelian algebra of central sequences, so the partition has to be found only for the points of a probability space, and there one F\o lner set and a greedy choice are enough.

The same argument with orbits gives a short proof of the theorem of Krieger and Connes that the injective factors of type \(\III_0\) with separable predual are classified by their flows of weights. We prove it in the form that every isomorphism of the flows comes from an isomorphism of the factors.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The results}

Let \(M\) be a factor with separable predual \(M_*\). The unitary group \(U(M)\) with the strong topology and the group \(\Aut(M)\) with the topology of pointwise norm convergence on \(M_*\) are Polish groups. Let \(\Int(M)\) be the group of the inner automorphisms and \(\cInt(M)\) its closure in \(\Aut(M)\), the group of the \emph{limits of inner automorphisms}. A bounded sequence \((x_n)\) in \(M\) is called \emph{central} if \(\|x_n\psi-\psi x_n\|\to0\) for all \(\psi\in M_*\). An automorphism \(\theta\) is \emph{centrally trivial} \cite{Con75} if \(\theta(x_n)-x_n\to0\) in the strong\(^*\) topology for all central sequences. The centrally trivial automorphisms form a normal subgroup of \(\Aut(M)\), and it contains the inner automorphisms.

Let \(G\) be a countable group and \(\lambda\colon G^3\to\TT\) a function. A \emph{twisted action} of \(G\) on \(M\) \emph{with the defect \(\lambda\)} consists of automorphisms \(\gamma_g\) and unitary elements \(c(g,h)\) of \(M\) such that for all \(g,h,k\in G\)
\begin{equation}\label{e:twisted}
\gamma_g\gamma_h=\Ad c(g,h)\circ\gamma_{gh},\qquad c(g,h)\,c(gh,k)=\lambda(g,h,k)\,\gamma_g(c(h,k))\,c(g,hk).
\end{equation}
If \(\lambda=1\) and \(c=1\), then this is an action. The reason for \(\lambda\) is the following. Let \(\kappa\) be a homomorphism of \(G\) into \(\Out(M)=\Aut(M)/\Int(M)\). We choose automorphisms \(\gamma_g\) in the classes \(\kappa(g)\) and unitary elements \(c(g,h)\) with the first property in \eqref{e:twisted}. Since \(M\) is a factor, they have the second property for some \(\lambda\), and \(\lambda\) is a 3-cocycle. Its class in \(H^3(G,\TT)\) depends only on \(\kappa\) and is called the \emph{obstruction} of \(\kappa\).

Let \((\gamma,c)\) be a twisted action with the defect \(\lambda\), let \(\theta\in\Aut(M)\), and let \(w=(w_g)_{g\in G}\) be a family of unitary elements of \(M\). Then
\begin{equation}\label{e:move}
\gamma'_g=\Ad w_g\circ\theta\gamma_g\theta^{-1},\qquad c'(g,h)=w_g\cdot\theta\gamma_g\theta^{-1}(w_h)\cdot\theta(c(g,h))\cdot w_{gh}^*
\end{equation}
is again a twisted action with the defect \(\lambda\); see Section~\ref{sec:actions}. Two actions \(\gamma\) and \(\gamma'\) are \emph{cocycle conjugate} if they are related by \eqref{e:move} with \(c=1\) and \(c'=1\).

\begin{maintheorem}\label{thm:A}
Let \(G\) be a countable amenable group and \(M\) a factor with separable predual. Let \((\gamma,c)\) and \((\gamma',c')\) be twisted actions of \(G\) on \(M\) with the same defect \(\lambda\). Suppose that \(\gamma_g'\gamma_g^{-1}\in\cInt(M)\) for all \(g\in G\) and that neither \(\gamma_g\) nor \(\gamma_g'\) is centrally trivial for \(g\ne e\). Then there are \(\theta\in\cInt(M)\) and unitary elements \(w_g\in M\) with \eqref{e:move}. If finitely many \(g\in G\) and neighbourhoods of \(\id\) in \(\Aut(M)\) and of \(1\) in \(U(M)\) are given and \((\gamma',c')\) is sufficiently near to \((\gamma,c)\), then we can choose \(\theta\) and these \(w_g\) in the neighbourhoods.
\end{maintheorem}

Here \((\gamma',c')\) is near to \((\gamma,c)\) if \(\gamma'_g\) is near to \(\gamma_g\) and \(c'(g,h)\) is near to \(c(g,h)\) for finitely many \(g\) and \(h\). All automorphisms of \(R\) are limits of inner automorphisms, and only the inner automorphisms of \(R\) are centrally trivial \cite[Theorem~3.2]{Con77}. So for \(M=R\) the hypotheses say that \(\gamma_g\) and \(\gamma_g'\) are outer for \(g\ne e\).

\begin{maincorollary}[Connes; Jones; Ocneanu]\label{cor:B}
Let \(G\) be a countable amenable group.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Any two actions of \(G\) on \(R\) for which all \(g\ne e\) act by outer automorphisms are cocycle conjugate.
\item Let \((\gamma,c)\) be a twisted action of \(G\) on \(R\) with the defect \(1\) such that \(\gamma_g\) is outer for \(g\ne e\). There are unitary elements \(v_g\in R\) with \(v_g\gamma_g(v_h)c(g,h)v_{gh}^*=1\) for all \(g,h\in G\). So \(g\mapsto\Ad v_g\circ\gamma_g\) is an action.
\item Two injective homomorphisms of \(G\) into \(\Out(R)\) are conjugate by an element of \(\Out(R)\) if and only if they have the same obstruction in \(H^3(G,\TT)\).
\end{enumerate}
\end{maincorollary}

The hypothesis that \(G\) is amenable is used only for the Rokhlin partition in Section~\ref{sec:rokhlin}. It cannot be left out: every countable group that is not amenable has two outer actions on \(R\) that are not cocycle conjugate \cite{Jon83}.

The second result concerns single automorphisms of algebras with a centre. An automorphism \(\kappa\) of an abelian von Neumann algebra \(Z\) is called \emph{free} if every projection \(e\ne0\) in \(Z\) contains a projection \(f\ne0\) with \(f\kappa(f)=0\).

\begin{maintheorem}\label{thm:C}
Let \(N\) be a von Neumann algebra with separable predual, and let \(\kappa_1\) and \(\kappa_2\) be automorphisms of \(N\) with \(\kappa_2\kappa_1^{-1}\in\cInt(N)\). Suppose that the restrictions of all powers \(\kappa_1^n\), \(n\ge1\), to the centre of \(N\) are free. Then there are a unitary element \(u\in N\) and an automorphism \(\beta\in\cInt(N)\) with
\[
\kappa_2=\Ad u\circ\beta\kappa_1\beta^{-1}.
\]
\end{maintheorem}

\begin{maincorollary}[Krieger; Connes; Hamachi]\label{cor:D}
Let \(M_1\) and \(M_2\) be injective factors of type \(\III_0\) with separable preduals. For every isomorphism \(\chi\) of the flow of weights of \(M_1\) onto the flow of weights of \(M_2\) there is an isomorphism of \(M_1\) onto \(M_2\) that induces \(\chi\).
\end{maincorollary}

\subsection{Earlier proofs}

Connes \cite{Con75,Con77} proved Corollary~\ref{cor:B} for cyclic groups, Jones \cite{Jon80} for finite groups, and Ocneanu \cite{Ocn85} for all countable amenable groups. His proof fills a volume of lecture notes. It contains a Rokhlin theorem for the algebra of central sequences, for which he uses families of F\o lner sets that pave the group, as Ornstein and Weiss \cite{OW87} did for actions on measure spaces, and the vanishing of the first and the second cohomology with estimates. Masuda \cite{Mas07,Mas13} simplified the proof with an intertwining argument in the style of Evans and Kishimoto \cite{EK97}, and he showed \cite[Theorem~5.1]{Mas13} that one F\o lner set is enough in the Rokhlin theorem. The articles \cite{Tak90,MT17} are surveys.

For two actions on a factor \(M\cong M\vnt R\) the first statement of Theorem~\ref{thm:A} is contained in \cite[Theorem~3.1]{Mas07}. For two actions on an arbitrary factor with separable predual it was proved by Nishihara \cite[Theorem~B]{Nis26}, also for locally compact groups with a compact open subgroup. For injective factors Masuda classified all twisted actions of \(G\) with the defect \(1\), also if some of the automorphisms are centrally trivial \cite[Theorem~2.3]{Mas13}, and the injective homomorphisms of \(G\) into \(\Out(M)\) \cite[Theorem~9.1]{Mas13}. For twisted actions on properly infinite factors the first statement is contained in a theorem of Tomatsu \cite[Theorem~D]{Tom18} on actions of amenable \(C^*\)-tensor categories, and a factor \(M\) of type \(\II_1\) can be replaced by \(M\vnt B(\ell^2)\). Popa \cite{Pop21} showed that every twisted action with the defect \(1\) of a countable amenable group by outer automorphisms on a factor of type \(\II_1\) with separable predual comes from an action. He also remarks that for finitely generated groups the uniqueness of the outer action on \(R\) follows from his classification of hyperfinite subfactors \cite{Pop94}, \cite[Section~6.3]{Pop23}.

Krieger \cite{Kri76} proved that the ergodic transformations of type \(\III\) are determined up to orbit equivalence by their associated flows. Simpler proofs are due to Hamachi and Osikawa \cite{HO81} and to Katznelson and Weiss \cite{KW91}. Together with the theorems of Connes \cite{Con76} this gives the classification of the injective factors of type \(\III_0\). That every automorphism of the flow of weights of such a factor comes from an automorphism of the factor is due to Hamachi \cite{Ham81}, see also \cite[Theorem~1.1]{SuT98}. Masuda and Tomatsu \cite[Theorem~6.17]{MT16} gave another proof of the classification. They derive it from their theorem on flows with the Rokhlin property, and they use that the modular automorphisms of an injective factor are limits of inner automorphisms. Theorem~\ref{thm:C} is a form of a cohomology lemma that is used in the proof of Krieger's theorem. Jones and Takesaki \cite[Appendix]{JT84} proved it for cocycles of hyperfinite equivalence relations with values in a Polish group, and Sutherland \cite[Theorem~5.5]{Sut85} for groups that vary with the point.

In our proofs of Theorems~\ref{thm:A} and~\ref{thm:C} the place of an intertwining argument is taken by Theorem~\ref{t:orbits}. For Theorem~\ref{thm:A} no theorem on the second cohomology is needed, and the Rokhlin partition is found with the points of a probability space. For the second statement of Theorem~\ref{thm:A} we know no source in this generality. For two actions on a factor \(M\cong M\vnt R\) Masuda \cite[Theorem~3.1]{Mas07} proved that the \(w_g\) can always be chosen near to \(1\) for finitely many \(g\).

Where the list of references gives an arXiv number, the numbers of the statements are those of the version on \url{arxiv.org}.

\subsection{The idea of the proofs}

In both theorems a Polish group acts continuously on a metric space \(X\), and we have to show that there is only one orbit. By a theorem of Effros and Ancel (Theorem~\ref{t:orbits}) it is enough that all orbits are dense and that for every point \(x\) and every neighbourhood \(V\) of \(1\) in the group the closure of \(Vx\) is a neighbourhood of \(x\). These are approximate statements. The infinitely many steps of an intertwining argument are needed only once, in the proof of this theorem, which takes half a page.

In Theorem~\ref{thm:A} the space \(X\) consists of all twisted actions with the defect \(\lambda\) that satisfy the hypotheses together with \((\gamma,c)\), and the group consists of the pairs \((w,\theta)\) in \eqref{e:move}. This is why actions, twisted actions and homomorphisms into \(\Out(M)\) can be treated together. The vanishing of the second cohomology is not used; for \(M=R\) it is a consequence. For the approximate statements we use projections \(e_s\) in the algebra of central sequences, indexed by the elements of a finite set \(F\subseteq G\), with the sum \(1\) and such that the elements of a given finite subset of \(G\) permute them almost like the elements of \(F\). If \eqref{e:move} were true with \(\theta=\id\), then \(w_g=c'(g,s)w_{gs}c(g,s)^*\gamma_g(w_s)^*\) for every \(s\in G\). In the place of the \(w_s\) we have only, for the elements \(s\) of a finite set, unitary elements \(u_s\) for which \(\Ad u_s\circ\gamma_s\) is near to \(\gamma'_s\). With them the right-hand side depends on \(s\). The average over \(s\) with the projections \(e_{gs}\) gives the right family \(w\).

To find the projections we show that \(G\) acts freely on an abelian algebra of central sequences (Proposition~\ref{p:gauss}). The sum of \(n\) independent copies of a self-adjoint central sequence with the trace \(0\), divided by \(\sqrt n\), behaves for large \(n\) like a Gaussian random variable, and such sums commute in the limit. Nishihara \cite[Lemma~2.4]{Nis26} constructs the same elements in this way and uses them for actions of compact groups. On the abelian algebra we can work with the points of a probability space. For a F\o lner set \(F\) a greedy choice gives a map \(\pi\) of the space into \(F\) such that \(\pi(kx)=k\,\pi(x)\) for the elements \(k\) of a given finite set and most points \(x\) (Lemma~\ref{l:onefolner}).

In Theorem~\ref{thm:C} a single projection of the centre takes the place of the partition. It is small, but finitely many of its images under \(\kappa_1\) cover the unit.

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. The proofs that are not taken from the literature have not yet been reviewed and understood in full by a human reader.

\section{Orbits of Polish groups}\label{sec:orbits}

\begin{theorem}[Effros; Ancel]\label{t:orbits}
Let a Polish group \(P\) act continuously on a metric space \(X\). Suppose that for every \(x\in X\) and every neighbourhood \(V\) of \(1\) in \(P\) the closure of \(Vx\) is a neighbourhood of \(x\). Then \(Vx\) itself is a neighbourhood of \(x\) for all \(x\) and \(V\). So all orbits are open and closed in \(X\).
\end{theorem}

Effros \cite{Eff65} proved this for transitive actions on Polish spaces, where the hypothesis follows from Baire's theorem. The following argument is Ancel's \cite{Anc87}.

\begin{proof}
Let \(d\) be the metric of \(X\), and let \(\varrho\) be a complete metric that defines the topology of \(P\). Let \(V\) be a neighbourhood of \(1\). There is a \(\delta>0\) such that \(b^{-1}a\in V\) if \(\varrho(a,1)<\delta\) and \(\varrho(b,1)<\delta\). For \(a\in P\) and \(n\ge0\) let \(V_n(a)\) be an open neighbourhood of \(1\) with \(\varrho(ga,a)<2^{-n-1}\delta\) for all \(g\in V_n(a)\). For \(z\in X\) let \(O_n(a,z)\) be the interior of the closure of \(V_n(a)z\). By hypothesis \(z\in O_n(a,z)\).

Let \(x\in X\) and \(y\in O_0(1,x)\). We construct elements \(a_n,b_n\in P\) with \(a_0=b_0=1\) and write \(x_n=a_nx\) and \(y_n=b_ny\). Suppose that \(y_n\in O_n(a_n,x_n)\); this is true for \(n=0\). The set \(O_n(b_n,y_n)\) is a neighbourhood of \(y_n\), and \(y_n\) belongs to the closure of \(V_n(a_n)x_n\). So there is a \(g\in V_n(a_n)\) such that \(x_{n+1}=gx_n\) belongs to \(O_n(b_n,y_n)\) and \(d(x_{n+1},y_n)<2^{-n}\). Let \(a_{n+1}=ga_n\). The set \(O_{n+1}(a_{n+1},x_{n+1})\) is a neighbourhood of \(x_{n+1}\), and \(x_{n+1}\) belongs to the closure of \(V_n(b_n)y_n\). So there is an \(h\in V_n(b_n)\) such that \(y_{n+1}=hy_n\) belongs to \(O_{n+1}(a_{n+1},x_{n+1})\) and \(d(y_{n+1},x_{n+1})<2^{-n}\). Let \(b_{n+1}=hb_n\).

Since \(\varrho(a_{n+1},a_n)<2^{-n-1}\delta\) for all \(n\), the sequence \((a_n)\) converges to an element \(a\) with \(\varrho(a,1)<\delta\). In the same way \(b_n\to b\) with \(\varrho(b,1)<\delta\). The sequences \(a_nx\) and \(b_ny\) have the same limit. So \(ax=by\) and \(y=b^{-1}ax\in Vx\). Hence \(Vx\) contains the neighbourhood \(O_0(1,x)\) of \(x\). In particular every orbit is a neighbourhood of each of its points, and its complement is a union of orbits.
\end{proof}

\section{A Rokhlin partition with one F\o lner set}\label{sec:rokhlin}

\subsection{Central sequences}

In this section \(M\) is a factor with separable predual, \(\varphi\) is a faithful normal state on \(M\), and \(\omega\) is a free ultrafilter on \(\NN\). We collect what we need from \cite[Section~2]{Con74} and \cite[Sections~1.1 and~2.1]{Con75}.

The bounded sequences \((x_n)\) in \(M\) with \(\lim_{n\to\omega}\|x_n\psi-\psi x_n\|=0\) for all \(\psi\in M_*\) form a \(C^*\)-algebra. The sequences that converge to \(0\) along \(\omega\) in the strong\(^*\) topology form an ideal of it, and the quotient \(M_\omega\) is a von Neumann algebra. If \(y=(y_n)\) belongs to \(M_\omega\), then the \(\sigma\)-weak limit of the sequence along \(\omega\) commutes with \(M\) and is a number. So
\begin{equation}\label{e:trace}
\lim_{n\to\omega}\psi(ay_n)=\psi(a)\,\tau_\omega(y)\qquad(a\in M,\ \psi\in M_*)
\end{equation}
with \(\tau_\omega(y)=\lim_{n\to\omega}\varphi(y_n)\), and \(\tau_\omega\) is a faithful normal tracial state on \(M_\omega\) that does not depend on \(\varphi\). Moreover \(ay_n-y_na\to0\) along \(\omega\) in the strong\(^*\) topology for \(a\in M\) \cite[Proposition~2.8]{Con74}. We write \(\|y\|_2=\tau_\omega(y^*y)^{1/2}\). Every automorphism \(\theta\) of \(M\) defines an automorphism \((y_n)\mapsto(\theta(y_n))\) of \(M_\omega\), which we also denote by \(\theta\). It preserves \(\tau_\omega\), and it is the identity if and only if \(\theta\) is centrally trivial. A partition of \(1\) into finitely many projections of \(M_\omega\) is represented by partitions of \(1\) into projections of \(M\).

The next two lemmas are proved by a choice of indices. The second one is McDuff's \cite{McD70}; Ocneanu calls it reindexation.

\begin{lemma}\label{l:limits}
Let \(J\) and \(Y\subseteq M_\omega\) be countable sets and \(\Gamma\) a countable group of automorphisms of \(M\). For every \(k\ge1\) let \((x_j^{(k)})_{j\in J}\) be a family in the unit ball of \(M_\omega\). There is a family \((x_j)_{j\in J}\) in the unit ball of \(M_\omega\) with
\[
\tau_\omega\bigl(p(x)\bigr)=\lim_{k\to\infty}\tau_\omega\bigl(p(x^{(k)})\bigr)
\]
for all polynomials \(p\) in the elements \(\theta(x_j)\), \(\theta(x_j)^*\), \(\theta\in\Gamma\), \(j\in J\), with coefficients in \(Y\cup Y^*\cup\CC\) for which the limit exists. In particular \(p(x)=0\) if \(\|p(x^{(k)})\|_2\to0\).
\end{lemma}

\begin{proof}
It is enough to consider countably many products \(p_1,p_2,\dots\) of such elements and of elements of \(Y\cup Y^*\), and after passing to a subsequence we can assume that the limits \(c_i\) exist for all \(p_i\) and that \(|\tau_\omega(p_i(x^{(k)}))-c_i|<\frac1k\) for \(i\le k\). We represent all elements by sequences in \(M\), those of \(x_j^{(k)}\) in the unit ball. Let \((\psi_i)\) be a dense sequence in \(M_*\) and \(J=\{j_1,j_2,\dots\}\). There are sets \(A_1\supseteq A_2\supseteq\cdots\) in \(\omega\) with \(A_k\subseteq\{n:n\ge k\}\) such that for \(n\in A_k\) and \(i,l\le k\)
\[
\|x^{(k)}_{j_l,n}\psi_i-\psi_ix^{(k)}_{j_l,n}\|<\tfrac1k,\qquad|\varphi(p_i(x_n^{(k)}))-c_i|<\tfrac1k .
\]
Let \(x_{j,n}=x_{j,n}^{(k)}\) for \(n\in A_k\setminus A_{k+1}\) and \(x_{j,n}=0\) for \(n\notin A_1\). For \(n\in A_k\) the inequalities hold for \(x_{j,n}\) in the place of \(x_{j,n}^{(k)}\). So these sequences define elements \(x_j\) with the required property. The last statement is the case of \(p^*p\).
\end{proof}

\begin{lemma}\label{l:reindex}
Let \(\Gamma\) be a countable group of automorphisms of \(M\), let \(Y\subseteq M_\omega\) be countable, and let \(N\subseteq M_\omega\) be a von Neumann algebra that is generated by a countable set and invariant under \(\Gamma\). There is an injective normal homomorphism \(T\colon N\to M_\omega\) with \(T(1)=1\) and
\[
T(x)y=yT(x),\qquad\tau_\omega(T(x)y)=\tau_\omega(x)\tau_\omega(y),\qquad\theta(T(x))=T(\theta(x))
\]
for \(x\in N\), \(y\in Y\) and \(\theta\in\Gamma\).
\end{lemma}

\begin{proof}
Let \(S\subseteq N\) be a countable \(\QQ[\ii]\)-algebra with \(1\in S\), \(S^*=S\) and \(\Gamma(S)=S\) that generates \(N\). We can assume that \(1\in Y\), and we represent the elements of \(S\) and \(Y\) by bounded sequences. Let \(n\in\NN\), and consider the first \(n\) elements \(s,t,\dots\) of \(S\), \(y\) of \(Y\), \(\zeta\) of \(\QQ[\ii]\), \(\theta\) of \(\Gamma\) and \(\psi\) of a dense sequence in \(M_*\). Since \(y_n\) is a fixed element of \(M\) and \((s_m)_m\) is a central sequence, there is by \eqref{e:trace} an index \(m=m(n)\) such that the elements \(s_m\psi-\psi s_m\) have a norm less than \(\frac1n\), the elements \(s_my_n-y_ns_m\), \((s+\zeta t)_m-s_m-\zeta t_m\), \((st)_m-s_mt_m\), \((s^*)_m-s_m^*\) and \(\theta(s)_m-\theta(s_m)\) differ from \(0\) by less than \(\frac1n\) in a metric for the strong\(^*\) topology on bounded sets, and \(|\varphi(s_my_n)-\tau_\omega(s)\varphi(y_n)|<\frac1n\). Let \(T(s)\) be represented by \((s_{m(n)})_n\). Then \(T\) is a homomorphism of \(S\) into \(M_\omega\) that preserves \(\tau_\omega\), and it extends to \(N\).
\end{proof}

\subsection{A free action on an abelian algebra}

\begin{proposition}\label{p:gauss}
Let \(\gamma_g\), \(g\in G\), be automorphisms of \(M\) such that \(\gamma_g\gamma_h\gamma_{gh}^{-1}\) is centrally trivial for all \(g,h\in G\) and \(\gamma_g\) is not centrally trivial for \(g\ne e\). Then \(G\) acts on \(M_\omega\) by the automorphisms \(\gamma_g\), and there is an abelian von Neumann algebra \(A\subseteq M_\omega\) with separable predual and \(1\in A\) that is invariant under this action such that \(\gamma_g\) is free on \(A\) for all \(g\ne e\).
\end{proposition}

\begin{proof}
\emph{Copies.} For \(g\ne e\) there is a self-adjoint \(a_g\in M_\omega\) with \(\tau_\omega(a_g)=0\) and \(\gamma_g(a_g)\ne a_g\). Let \(V\) be the vector space over \(\QQ\) that is generated by all \(\gamma_h(a_g)\). It is countable and invariant under \(G\), and its elements are self-adjoint with the trace \(0\). Let \(N\) be the von Neumann algebra generated by \(V\) and \(1\). By repeated use of Lemma~\ref{l:reindex} we get injective normal homomorphisms \(T_1,T_2,\dots\) of \(N\) into \(M_\omega\) that commute with the \(\gamma_h\) and whose ranges commute with each other, with \(\tau_\omega(T_1(x_1)\cdots T_n(x_n))=\tau_\omega(x_1)\cdots\tau_\omega(x_n)\). For \(a\in V\) let
\[
W_n(a)=\exp\Bigl(\frac{\ii}{\sqrt n}\sum_{r=1}^nT_r(a)\Bigr)=\prod_{r=1}^nT_r\bigl(\ee^{\ii a/\sqrt n}\bigr).
\]

\emph{The limit.} Let \(a_1,\dots,a_k\in V\) and \(a=\sum_ja_j\). The product \(U_n=\ee^{\ii a_1/\sqrt n}\cdots\ee^{\ii a_k/\sqrt n}\) satisfies
\[
U_n=1+\frac{\ii}{\sqrt n}\,a-\frac1n\Bigl(\frac12\sum_ja_j^2+\sum_{i<j}a_ia_j\Bigr)+O(n^{-3/2})
\]
in the norm. Since \(\tau_\omega(a_ia_j)=\tau_\omega(a_ja_i)\), the trace of the bracket is \(\frac12\|a\|_2^2\). As the ranges of the \(T_r\) commute, \(W_n(a_1)\cdots W_n(a_k)=T_1(U_n)\cdots T_n(U_n)\), and hence
\[
\tau_\omega\bigl(W_n(a_1)\cdots W_n(a_k)\bigr)=\Bigl(1-\frac1{2n}\|a\|_2^2+O(n^{-3/2})\Bigr)^n\longrightarrow\ee^{-\|a\|_2^2/2}.
\]
By Lemma~\ref{l:limits} there are unitary elements \(W(a)\in M_\omega\), \(a\in V\), with \(\gamma_h(W(a))=W(\gamma_h(a))\) and
\begin{equation}\label{e:gauss}
\tau_\omega\bigl(W(a_1)\cdots W(a_k)\bigr)=\exp\Bigl(-\tfrac12\Bigl\|\sum_ja_j\Bigr\|_2^2\Bigr)\qquad(a_1,\dots,a_k\in V).
\end{equation}

\emph{The algebra \(A\).} A unitary element with the trace \(1\) is equal to \(1\). By \eqref{e:gauss} this applies to \(W(-a)W(a)\) and to \(W(-a-b)W(a)W(b)\). Hence \(W(a)^*=W(-a)\) and \(W(a)W(b)=W(a+b)\) for \(a,b\in V\). So the \(W(a)\) commute with each other, and the von Neumann algebra \(A\) that they generate is abelian and invariant under \(G\). It has a separable predual, because the countable set of the \(W(a)\) spans a dense subspace of \(L^2(A,\tau_\omega)\).

\emph{Freeness.} Let \(g\ne e\), and let \(z\in A\) be the largest projection with \(\gamma_g(x)=x\) for all \(x\in Az\). The automorphism \(\gamma_g\) is free on \(A\) if and only if \(z=0\). Let \(b=\gamma_g(a_g)-a_g\ne0\). For \(t\in\QQ\) we have \(W(ta_g)z=\gamma_g(W(ta_g)z)=W(t\gamma_g(a_g))z\), and so \(W(tb)z=z\). By \eqref{e:gauss}
\[
\tau_\omega\bigl(W(c)^*W(tb)\bigr)=\exp\bigl(-\tfrac12\|tb-c\|_2^2\bigr)\longrightarrow0\qquad(t\to\infty)
\]
for all \(c\in V\). So \(W(tb)\) converges weakly to \(0\) in \(L^2(A,\tau_\omega)\). Hence \(\tau_\omega(z)=\tau_\omega(W(tb)z)\to0\), and \(z=0\).
\end{proof}

\subsection{Points}

A countable group \(G\) is amenable if and only if for every finite set \(K\subseteq G\) and every \(\eps>0\) there is a finite set \(F\ne\emptyset\) in \(G\) such that the set \(\partial_KF=\{s\in F:Ks\not\subseteq F\}\) has less than \(\eps|F|\) elements.

\begin{lemma}\label{l:onefolner}
Let a countable group \(G\) act on a standard probability space \((X,\mu)\) by transformations that preserve \(\mu\), and suppose that for \(g\ne e\) we have \(gx\ne x\) for almost all \(x\). Let \(K=K^{-1}\) and \(F\) be finite subsets of \(G\) with \(e\in K\) and \(|\partial_KF|<\eps|F|\). There is a measurable map \(\pi\colon X\to F\) with
\[
\mu\{x:\pi(kx)\ne k\,\pi(x)\}\le2\eps\qquad(k\in K).
\]
\end{lemma}

\begin{proof}
We write \(\partial F=\partial_KF\) and define \(\pi\) step by step on larger and larger parts of \(X\). Let \(Y\subseteq X\) be the part on which \(\pi\) is not yet defined, and let \(\mu(Y)>0\). For \(x\in X\) let \(h(x)=|\partial F\,x\cap Y|-\eps|Fx\cap Y|\). For every finite set \(E\subseteq G\) the integral of \(|Ex\cap Y|=\sum_{s\in E}1_Y(sx)\) is \(|E|\mu(Y)\). So
\[
\int h\dd\mu=-\delta|F|\mu(Y),\qquad\delta=\eps-\frac{|\partial F|}{|F|}>0 .
\]
Since \(h\ge-\eps|F|\), the set \(\{h<0\}\) has at least the measure \(\frac\delta\eps\mu(Y)\). Let \(D=F^{-1}F\), and let \(B\) be a measurable subset of \(\{h<0\}\) with \(gB\cap B=\emptyset\) for all \(g\in D\setminus\{e\}\) that is maximal up to null sets. Every set of positive measure contains a subset of positive measure that is disjoint from its translates by the elements of \(D\setminus\{e\}\). So \(\{h<0\}\subseteq\bigcup_{g\in D}gB\) up to a null set, because otherwise \(B\) could be enlarged. Hence
\begin{equation}\label{e:base}
\mu(B)\ge\frac{\delta}{\eps|D|}\,\mu(Y).
\end{equation}
The sets \(sB\), \(s\in F\), are disjoint. For \(x\in B\) and \(s\in F\) with \(sx\in Y\) we define \(\pi(sx)=s\). The set \(Y'=FB\cap Y\) of the new points has the measure \(\int_B|Fx\cap Y|\dd\mu(x)\ge\mu(B)\), because \(h(x)<0\) implies \(Fx\cap Y\ne\emptyset\). The set of the new points \(y\) with \(\pi(y)\in\partial F\) has the measure
\[
\int_B|\partial F\,x\cap Y|\dd\mu(x)\le\eps\int_B|Fx\cap Y|\dd\mu(x)=\eps\,\mu(Y').
\]
Then we continue with \(Y\setminus Y'\) in the place of \(Y\). By \eqref{e:base} every step diminishes the measure of \(Y\) at least by a fixed factor less than \(1\). So after countably many steps \(\pi\) is defined almost everywhere, and the set \(X_0=\{x:\pi(x)\in\partial F\}\) has at most the measure \(\eps\).

Let \(B_1,B_2,\dots\) be the sets \(B\) in the successive steps. Let \(k\in K\), and let \(y\) be a point with \(y\notin X_0\) and \(ky\notin X_0\). We show that \(\pi(ky)=k\,\pi(y)\) up to null sets. This is enough, because \(\mu(X_0\cup k^{-1}X_0)\le2\eps\). Let \(y=sx\) with \(x\in B_j\) and \(s=\pi(y)\), and \(ky=s'x'\) with \(x'\in B_i\) and \(s'=\pi(ky)\). Since \(s,s'\notin\partial F\) and \(K=K^{-1}\), both \(ks\) and \(k^{-1}s'\) belong to \(F\). If \(i<j\), then \(y=k^{-1}s'x'\in FB_i\) would have got its value in step \(i\) at the latest, and not in step \(j\). If \(i>j\), then \(ky=ksx\in FB_j\) would have got its value in step \(j\) at the latest. So \(i=j\) and \(ksx=s'x'\) with \(x,x'\in B_i\). Since the sets \(tB_i\), \(t\in F\), are disjoint, \(ks=s'\).
\end{proof}

\subsection{The partition}

\begin{theorem}[Connes; Ocneanu; Masuda]\label{t:rokhlin}
Let \(G\) be a countable amenable group. For every finite set \(K\subseteq G\) and every \(\eps>0\) there is a finite set \(F\subseteq G\) with the following property. If \(\gamma_g\), \(g\in G\), are automorphisms of \(M\) as in Proposition~\textup{\ref{p:gauss}}, then there are projections \(e_s\in M_\omega\), \(s\in F\), with \(\sum_{s\in F}e_s=1\) such that all \(\gamma_g(e_s)\) commute with each other and
\begin{equation}\label{e:rokhlin}
\sum_{s\in G}\tau_\omega\bigl(|\gamma_k(e_s)-e_{ks}|\bigr)\le\eps\qquad(k\in K),
\end{equation}
where \(e_s=0\) for \(s\notin F\).
\end{theorem}

\begin{proof}
We can assume that \(e\in K=K^{-1}\). Let \(F\) satisfy \(|\partial_KF|<\frac\eps4|F|\). Let \(A=L^\infty(X,\mu)\) be the algebra in Proposition~\ref{p:gauss}, where \((X,\mu)\) is a standard probability space and \(\tau_\omega\) is the integral. The action on \(A\) comes from an action of \(G\) on \(X\) as in Lemma~\ref{l:onefolner}, \(\gamma_g(f)(x)=f(g^{-1}x)\). Let \(\pi\) be the map in the lemma for \(\frac\eps4\), and let \(e_s\) be the characteristic function of \(\{x:\pi(x)=s\}\). Then \(\gamma_k(e_s)\) is the characteristic function of \(\{x:k\,\pi(k^{-1}x)=ks\}\). So \(\sum_s|\gamma_k(e_s)-e_{ks}|\) is \(2\) at the points \(x\) with \(\pi(x)\ne k\,\pi(k^{-1}x)\) and \(0\) at all others, and the measure of the set of these points is at most \(\frac\eps2\).
\end{proof}

We shall use the theorem in the following way. Let \(p_s=\gamma_k(e_s)-e_{ks}\) for \(s\in G\). These elements commute with each other, only finitely many of them are different from \(0\), and \(\sum_s|p_s|\le\sum_s\gamma_k(e_s)+\sum_se_{ks}=2\). So
\begin{equation}\label{e:square}
\sum_{s,t\in G}\tau_\omega(|p_s||p_t|)\le2\eps .
\end{equation}

\section{The twisted actions form one orbit}\label{sec:actions}

In this section \(M\), \(\varphi\) and \(\omega\) are as in Section~\ref{sec:rokhlin}, and \(G\) is a countable amenable group.

\subsection{The group}

Let \((w,\theta)\) act on the twisted actions by \eqref{e:move}, \((w,\theta)(\gamma,c)=(\gamma',c')\). For \(\theta=\id\) we have \(\gamma'_g\gamma'_h=\Ad(w_g\gamma_g(w_h)c(g,h))\circ\gamma_{gh}=\Ad c'(g,h)\circ\gamma'_{gh}\) and
\begin{align*}
c'(g,h)\,c'(gh,k)&=w_g\gamma_g(w_h)\,\gamma_g\gamma_h(w_k)\,c(g,h)c(gh,k)\,w_{ghk}^*,\\
\gamma'_g(c'(h,k))\,c'(g,hk)&=w_g\gamma_g(w_h)\,\gamma_g\gamma_h(w_k)\,\gamma_g(c(h,k))c(g,hk)\,w_{ghk}^*.
\end{align*}
So \((\gamma',c')\) has the same defect as \((\gamma,c)\). For \(w=1\) this is clear, and the general case follows. A calculation shows that this is an action of the group
\[
\cG=U(M)^G\rtimes\cInt(M),\qquad(w,\theta)(w',\theta')=\bigl((w_g\,\theta(w'_g))_g,\theta\theta'\bigr).
\]
With the product topology \(\cG\) is a Polish group. For every unitary \(z\in M\)
\begin{equation}\label{e:fixes}
\bigl((\gamma_g(z)z^*)_g,\Ad z\bigr)(\gamma,c)=(\gamma,c).
\end{equation}
For let \(v_g=\gamma_g(z)z^*\) and \(\theta=\Ad z\). Then \(\Ad v_g\circ\theta\gamma_g\theta^{-1}=\Ad\gamma_g(z)\circ\gamma_g\circ\Ad z^*=\gamma_g\), and so
\[
v_g\cdot\theta\gamma_g\theta^{-1}(v_h)\cdot\theta(c(g,h))\cdot v_{gh}^*=\gamma_g(v_h)\,v_g\,z\,c(g,h)\,z^*v_{gh}^*=\gamma_g\gamma_h(z)\,c(g,h)\,\gamma_{gh}(z)^*=c(g,h).
\]

\subsection{Averages over partitions}

Let \(\cQ\) be the \(C^*\)-algebra generated by \(M\), as constant sequences, and by the sequences that define elements of \(M_\omega\), modulo the sequences that converge to \(0\) along \(\omega\) in the strong\(^*\) topology. It contains \(M\) and \(M_\omega\), and these two algebras commute with each other. The automorphisms of \(M\) act on \(\cQ\). For \(x=(x_n)\in\cQ\) let \(\|x\|_\varphi=\lim_{n\to\omega}\varphi(x_n^*x_n)^{1/2}\).

\begin{lemma}\label{l:average}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For \(a_i\in M\) and \(y_i\in M_\omega\) we have \(\bigl\|\sum_ia_iy_i\bigr\|_\varphi^2=\sum_{i,j}\varphi(a_i^*a_j)\,\tau_\omega(y_i^*y_j)\).
\item Let \(e_s\in M_\omega\), \(s\in F\), be projections with the sum \(1\), \(F\) finite, and let \(v_s\in M\) be unitary elements. The element \(v=\sum_se_sv_s\) of \(\cQ\) is represented by a sequence of unitary elements \(v_n\in M\), and for all \(\psi,\psi'\in M_*\)
\[
\lim_{n\to\omega}\|\psi\circ\Ad v_n-\psi'\|\le\max_{s\in F}\|\psi\circ\Ad v_s-\psi'\| .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) follows from \eqref{e:trace}, because \(M\) and \(M_\omega\) commute.

(b) Let \(v_s=\ee^{\ii h_s}\) with self-adjoint \(h_s\in M\). Then \(v=\ee^{\ii h}\) with \(h=\sum_se_sh_s\), and \(h\) is represented by self-adjoint elements \(h_n\) of \(M\). So we can take \(v_n=\ee^{\ii h_n}\). Let \((e_{s,n})_{s\in F}\) be partitions of \(1\) into projections of \(M\) that represent the \(e_s\). For \(a\in M\) let \(a\psi\) and \(\psi a\) be the functionals \(x\mapsto\psi(xa)\) and \(x\mapsto\psi(ax)\). If a bounded sequence \((z_n)\) converges to \(0\) along \(\omega\) in the strong\(^*\) topology, then so do \(z_n\psi\) and \(\psi z_n\) in the norm. The \(e_{s,n}\) almost commute with the elements of \(M\) and of \(M_*\). So \(\psi\circ\Ad v_n=v_n^*\psi v_n\) differs by null sequences from \(\sum_{s,t}v_s^*e_{s,n}\psi e_{t,n}v_t\), from \(\sum_sv_s^*\psi v_se_{s,n}\) and from \(\sum_se_{s,n}(\psi\circ\Ad v_s)\). With \(\chi_s=\psi\circ\Ad v_s-\psi'\) we get
\[
\lim_{n\to\omega}\|\psi\circ\Ad v_n-\psi'\|=\lim_{n\to\omega}\Bigl\|\sum_se_{s,n}\chi_s\Bigr\| .
\]
It remains to show that \(\lim_n\|e_{s,n}\chi\|\le\tau_\omega(e_s)\|\chi\|\) for \(\chi\in M_*\). Let \(\chi=u|\chi|\) be the polar decomposition. Then \(e_{s,n}\chi\) differs by a null sequence from \(ue_{s,n}|\chi|e_{s,n}\), whose norm is at most \(|\chi|(e_{s,n})\), and this number converges to \(\tau_\omega(e_s)\|\chi\|\) by \eqref{e:trace}.
\end{proof}

On the unitary group \(U(M)\) the strong and the strong\(^*\) topology agree. So a unitary element \(u\in M\) is near to \(u_0\) if \(\varphi\bigl((u-u_0)(u-u_0)^*\bigr)\) is small. We shall only estimate these numbers, that is, the seminorm \(\|D^*\|_\varphi\) for differences \(D\). Then unitary factors on the right of \(D\) do not matter: \(\|(Dv)^*\|_\varphi=\|D^*\|_\varphi\).

\subsection{Proof of Theorem~\ref{thm:A}}

Let \(X\) be the set of all twisted actions \((\gamma',c')\) of \(G\) on \(M\) with the defect \(\lambda\) such that \(\gamma_g'\gamma_g^{-1}\in\cInt(M)\) for all \(g\in G\) and \(\gamma_g'\) is not centrally trivial for \(g\ne e\). It is a subset of the metrizable space \(\Aut(M)^G\times U(M)^{G\times G}\), and \(\cG\) acts on it continuously, because the limits of inner automorphisms and the centrally trivial automorphisms form normal subgroups of \(\Aut(M)\). The theorem says that \(\cG\) has only one orbit on \(X\) and that \(Vx\) is a neighbourhood of \(x\) for all \(x\in X\) and all neighbourhoods \(V\) of \(1\) in \(\cG\). We prove two statements.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item For every \(x\in X\) the points \((w,\id)x\) with \(w\in U(M)^G\) are dense in \(X\).
\item For every \(x\in X\) and every neighbourhood \(V\) of \(1\) in \(\cG\) there is an open neighbourhood \(O\) of \(x\) in \(X\) such that all points \((w,\id)x\) that lie in \(O\) belong to \(Vx\).
\end{enumerate}
By (A) and (B) the set \(O\) is contained in the closure of \(Vx\). So the hypothesis of Theorem~\ref{t:orbits} is satisfied, and \(Vx\) is a neighbourhood of \(x\). All orbits are open and closed, and by (A) they are dense. So there is only one.

\begin{proof}[Proof of \textup{(A)}]
Let \(x=(\gamma,c)\) and \(x'=(\gamma',c')\) be points of \(X\), let \(K=K^{-1}\) be a finite subset of \(G\) with \(e\in K\), and let \(\eps>0\). We look for a family \(w\) such that \((\gamma'',c'')=(w,\id)x\) is near to \((\gamma',c')\) at the elements of \(K\).

Let \(F\) be the set in Theorem~\ref{t:rokhlin} for \(K\) and \(\eps\), and let \(E=K^2F\). There are unitary elements \(u_s\in M\), \(s\in G\), such that \(\Ad u_s\circ\gamma_s\) is as near to \(\gamma'_s\) as we want for \(s\in E\). We replace \(x\) by \((u,\id)x\). This does not change the set of the points \((w,\id)x\), and it does not change the automorphisms of \(M_\omega\) that belong to the \(\gamma_g\). So we can assume that \(\gamma_s\) is near to \(\gamma'_s\) for \(s\in E\). In this proof a quantity is called \emph{small} if it is as small as we want when the \(\gamma_s\), \(s\in E\), are sufficiently near to the \(\gamma_s'\), while \(\gamma'\), \(c'\), \(K\), \(\eps\) and \(F\) are fixed. Let \((e_s)\) be the projections in Theorem~\ref{t:rokhlin} for \((\gamma_g)\).

\emph{The elements \(b(g,s)\).} For \(g\in K^2\) and \(s\in G\) with \(s,gs\in E\) let \(b(g,s)=c'(g,s)\,c(g,s)^*\). By \eqref{e:twisted} we have \(\Ad c(g,s)^*\circ\gamma_g=\gamma_{gs}\gamma_s^{-1}\), and the same for \((\gamma',c')\). Hence
\begin{equation}\label{e:first}
\Ad b(g,s)\circ\gamma_g=\Ad c'(g,s)\circ\gamma_{gs}\gamma_s^{-1}\quad\text{is near to}\quad\Ad c'(g,s)\circ\gamma'_{gs}\gamma'^{-1}_s=\gamma'_g .
\end{equation}
Let \(g,h\in K\) and \(s,hs,ghs\in E\), and let
\begin{equation}\label{e:second}
\Delta=b(g,hs)\,\gamma_g(b(h,s))-c'(g,h)\,b(gh,s)\,c(g,h)^* .
\end{equation}
We claim that \(\|\Delta^*\|_\varphi\) is small. Let \(a=c'(h,s)\) and \(d=c(g,hs)^*\gamma_g(c(h,s))^*\). Since \(c(g,hs)^*\gamma_g(a)=\gamma_{ghs}\gamma_{hs}^{-1}(a)\,c(g,hs)^*\), the first term in \eqref{e:second} is
\[
c'(g,hs)\,c(g,hs)^*\,\gamma_g(a)\,\gamma_g(c(h,s))^*=c'(g,hs)\cdot\gamma_{ghs}\gamma_{hs}^{-1}(a)\cdot d .
\]
By \eqref{e:twisted} for \(c'\) and for \(c\) the second term is
\begin{align*}
c'(g,h)c'(gh,s)\bigl(c(g,h)c(gh,s)\bigr)^*&=\lambda(g,h,s)\,\gamma'_g(a)\,c'(g,hs)\cdot\overline{\lambda(g,h,s)}\,d\\
&=c'(g,hs)\cdot\gamma'_{ghs}\gamma'^{-1}_{hs}(a)\cdot d .
\end{align*}
So \(\Delta=c'(g,hs)\,\bigl(\gamma_{ghs}\gamma_{hs}^{-1}(a)-\gamma'_{ghs}\gamma'^{-1}_{hs}(a)\bigr)\,d\), where \(d\) is unitary, \(a\) and \(c'(g,hs)\) are fixed, and \(\gamma_{ghs}\gamma_{hs}^{-1}\) is near to \(\gamma'_{ghs}\gamma'^{-1}_{hs}\). This proves the claim.

\emph{The family \(w\).} For \(g\in K^2\) let
\[
w_g=\sum_{t\in F}e_t\,b(g,g^{-1}t)\in\cQ .
\]
By Lemma~\ref{l:average} (b) these elements are represented by unitary elements \(w_{g,n}\) of \(M\). For \(g\notin K^2\) let \(w_{g,n}=1\). By the same lemma, with \(\psi'=\psi\circ\gamma_g'\gamma_g^{-1}\), and by \eqref{e:first} the numbers \(\lim_n\|\psi\circ\Ad w_{g,n}\circ\gamma_g-\psi\circ\gamma'_g\|\) are small for \(g\in K^2\) and \(\psi\in M_*\).

Let \(g,h\in K\). It remains to compare \(c''(g,h)=w_g\gamma_g(w_h)c(g,h)w_{gh}^*\in\cQ\) with \(c'(g,h)\). Let \(p_t=\gamma_g(e_t)-e_{gt}\) for \(t\in G\) and \(y_t=\gamma_g(b(h,h^{-1}t))\) for \(t\in F\cup g^{-1}F\). Then \(\gamma_g(w_h)=\sum_te_{gt}y_t+\sum_tp_ty_t\). With \(r=gt\) the first sum gives
\[
w_g\sum_te_{gt}y_t=\sum_{r\in F}e_r\,b(g,g^{-1}r)\,\gamma_g\bigl(b(h,h^{-1}g^{-1}r)\bigr)=c'(g,h)\,w_{gh}\,c(g,h)^*+\sum_{r\in F}e_r\Delta_r ,
\]
where \(\Delta_r\) is the element \eqref{e:second} for \(s=(gh)^{-1}r\). So
\[
c''(g,h)-c'(g,h)=D\,c(g,h)w_{gh}^*,\qquad D=\sum_{r\in F}e_r\Delta_r+w_g\sum_tp_ty_t .
\]
By Lemma~\ref{l:average} (a) \(\|\sum_re_r\Delta_r^*\|_\varphi\le\max_r\|\Delta_r^*\|_\varphi\), and this is small. With \(b_r=b(g,g^{-1}r)\) and \eqref{e:square}
\[
\Bigl\|\sum_tp_ty_t^*w_g^*\Bigr\|_\varphi^2=\Bigl\|\sum_{r,t}e_rp_t\,y_t^*b_r^*\Bigr\|_\varphi^2=\sum_{r,s,t}\varphi(b_ry_sy_t^*b_r^*)\,\tau_\omega(e_rp_sp_t)\le\sum_{s,t}\tau_\omega(|p_s||p_t|)\le2\eps .
\]
So \(\|(c''(g,h)-c'(g,h))^*\|_\varphi=\|D^*\|_\varphi\) is at most \(\sqrt{2\eps}\) plus a small number. If we choose first \(\eps\), then the \(u_s\) and then \(n\) in a suitable set of the ultrafilter, then \((w_{g,n})_g\) is the required family.
\end{proof}

\begin{proof}[Proof of \textup{(B)}]
Let \(x=(\gamma,c)\). There is a finite set \(K=K^{-1}\ni e\) in \(G\) such that \((u,\theta)\in V\) if \(\theta\) is sufficiently near to \(\id\) and the \(u_g\) with \(g\in K\) are sufficiently near to \(1\). Let \(\eps>0\), and let \(F\) and \((e_s)\) be as in Theorem~\ref{t:rokhlin} for \(K\), \(\eps\) and \((\gamma_g)\). Let \((w,\id)x=(\gamma'',c'')\) be a point of \(X\) near to \(x\). Then \(c''(g,s)\) is near to \(c(g,s)\) for \(g\in K\) and \(s\in F\), and \(\Ad w_s=\gamma_s''\gamma_s^{-1}\) is near to \(\id\) for \(s\in F\cup KF\). Let
\[
z=\sum_{s\in F}e_sw_s\in\cQ ,
\]
represented by unitary elements \(z_n\in M\). By Lemma~\ref{l:average} (b), with \(\psi'=\psi\), the automorphisms \(\Ad z_n\) are near to \(\id\) for all \(n\) in a set of the ultrafilter. By \eqref{e:fixes}
\[
(w,\id)x=(u_n,\Ad z_n)x,\qquad u_{g,n}=w_g\gamma_g(z_n)z_n^* .
\]
We have to show that \(u_{g,n}\) is near to \(1\) for \(g\in K\). By \eqref{e:move} we have \(w_g\gamma_g(w_s)=c''(g,s)w_{gs}c(g,s)^*=q_sw_{gs}\) with \(q_s=c''(g,s)\cdot\Ad w_{gs}(c(g,s)^*)\). For \(s\in F\) the unitary element \(q_s\) is near to \(c(g,s)c(g,s)^*=1\). Let \(p_s=\gamma_g(e_s)-e_{gs}\) for \(s\in G\). In \(\cQ\) we get
\[
D=w_g\gamma_g(z)-z=\sum_{s\in F}\gamma_g(e_s)(q_s-1)w_{gs}+\sum_{s\in G}p_sw_{gs}.
\]
By Lemma~\ref{l:average} (a) and \eqref{e:square}
\[
\|D^*\|_\varphi\le\max_{s\in F}\|(q_s-1)^*\|_\varphi+\Bigl(\sum_{s,t}\varphi(w_{gs}w_{gt}^*)\,\tau_\omega(p_sp_t)\Bigr)^{1/2}\le\max_{s\in F}\|(q_s-1)^*\|_\varphi+\sqrt{2\eps}.
\]
Since \(u_{g,n}-1\) represents \(Dz^*\), the limit of the numbers \(\varphi\bigl((u_{g,n}-1)(u_{g,n}-1)^*\bigr)^{1/2}\) is \(\|D^*\|_\varphi\). So if \(\eps\) is chosen first and then the neighbourhood \(O\) of \(x\), we get \((u_n,\Ad z_n)\in V\) for some \(n\).
\end{proof}

This completes the proof of Theorem~\ref{thm:A}. \qed

\begin{proof}[Proof of Corollary~\textup{\ref{cor:B}}]
As we have seen, Theorem~\ref{thm:A} applies to all twisted actions of \(G\) on \(R\) with the same defect for which the \(\gamma_g\), \(g\ne e\), are outer. (a) is the case \(c=c'=1\). (b) The translations of the index set give an action \(\sigma\) of \(G\) on \(\bigotimes_{G\times\NN}M_2(\CC)\cong R\) with outer \(\sigma_g\) for \(g\ne e\). By Theorem~\ref{thm:A} \(\gamma_g=\Ad w_g\circ\theta\sigma_g\theta^{-1}\) and \(c(g,h)=w_g\cdot\theta\sigma_g\theta^{-1}(w_h)\cdot w_{gh}^*\), and \(v_g=w_g^*\) has the required property. (c) Conjugate homomorphisms have the same obstruction. Conversely let the obstructions be the same. We choose twisted actions for the two homomorphisms and multiply the elements \(c'(g,h)\) of the second one by numbers such that both have the same defect. Then Theorem~\ref{thm:A} applies, and the class of \(\theta\) in \(\Out(R)\) conjugates one homomorphism to the other.
\end{proof}

\begin{remark}\label{r:injective}
Let \(M\) be any injective factor with separable predual. An automorphism of \(M\) is a limit of inner automorphisms if and only if its module, that is, its action on the flow of weights, is trivial. For the type \(\II\) this is due to Connes \cite[Theorem~3.2]{Con77}, \cite[proof of Corollary~6]{Con75}. For the type \(\III\) he announced it, and Kawahigashi, Sutherland and Takesaki \cite[Theorem~1]{KST92} proved it. So in Theorem~\ref{thm:A} the hypothesis on \(\gamma'_g\gamma_g^{-1}\) means for these factors that \(\gamma_g\) and \(\gamma_g'\) have the same module. For two actions this case of the theorem is \cite[Corollary~3.5]{Mas07}. If some of the automorphisms \(\gamma_g\) are centrally trivial, then there are more invariants. The actions of countable amenable groups on injective factors were classified in this generality by Ocneanu \cite{Ocn85} for the type \(\II\), by Sutherland and Takesaki \cite{SuT89} for the types \(\III_\lambda\) with \(\lambda\ne1\), by Katayama, Sutherland and Takesaki \cite{KtST98} for the type \(\III_1\), and by Masuda \cite[Theorem~2.3]{Mas13} with one proof for all types. The injective homomorphisms into \(\Out(M)\) were classified by Katayama and Takesaki \cite{KtT03,KtT04} and by Masuda \cite[Theorem~9.1]{Mas13}.
\end{remark}

\section{Automorphisms that act freely on the centre}\label{sec:krieger}

\subsection{Proof of Theorem~\ref{thm:C}}

\begin{lemma}\label{l:small}
Let \(\kappa\) be an automorphism of an abelian von Neumann algebra \(Z\) for which all \(\kappa^n\), \(n\ge1\), are free. Let \(\varphi\in Z_*\) be positive and \(\eps>0\). There are a projection \(c\in Z\) and a number \(m\) with \(\varphi(c)\le\eps\) and \(\bigvee_{j=0}^m\kappa^j(c)=1\).
\end{lemma}

\begin{proof}
Let \(k\ge1\) with \(\varphi(1)\le(k+1)\eps\). By Zorn's lemma there is a maximal projection \(p\in Z\) with \(p\,\kappa^j(p)=0\) for \(1\le j\le k\). Let \(q=1-\bigvee_{|j|\le k}\kappa^j(p)\). If \(q\ne0\), then we apply the freeness of \(\kappa,\dots,\kappa^k\) one after the other and find a projection \(r\ne0\) with \(r\le q\) and \(r\,\kappa^j(r)=0\) for \(1\le j\le k\). Since \(r\) is orthogonal to \(\kappa^{j}(p)\) and \(\kappa^{-j}(p)\), the projection \(p+r\) contradicts the maximality of \(p\). So \(\bigvee_{j=0}^{2k}\kappa^j(p)=1\). The projections \(p,\kappa(p),\dots,\kappa^k(p)\) are orthogonal to each other. So \(\varphi(\kappa^i(p))\le\varphi(1)/(k+1)\le\eps\) for some \(i\le k\), and we can take \(c=\kappa^i(p)\) and \(m=2k\).
\end{proof}

\begin{lemma}\label{l:coboundary}
Let \(N\) be a von Neumann algebra with separable predual and \(\kappa\) an automorphism of \(N\) such that the restrictions of all \(\kappa^n\), \(n\ge1\), to the centre \(Z(N)\) are free. Let \(V\) be a neighbourhood of \(1\) in \(U(N)\) and \(\cV\) a neighbourhood of \(\id\) in \(\Aut(N)\). There is an open neighbourhood \(\cW\) of \(\id\) in \(\Aut(N)\) such that every unitary element \(v\in N\) with \(\Ad v\in\cW\) is of the form \(v=u\,w\,\kappa(w)^*\) with \(u\in V\) and a unitary \(w\in N\) with \(\Ad w\in\cV\).
\end{lemma}

\begin{proof}
Let \(\varphi\) be a faithful normal state on \(N\), and let \(\delta>0\) be such that \(V\) contains all unitary \(u\) with \(\varphi((u-1)^*(u-1))\le\delta^2\). Let \(c\in Z(N)\) and \(m\) be as in Lemma~\ref{l:small} for \(\varphi|_{Z(N)}\) and \(\eps=\delta^2/4\). Let \(e_0=c\) and \(e_j=(1-c)\kappa(e_{j-1})\) for \(1\le j\le m\). Then \(e_j=\kappa^j(c)\prod_{i<j}(1-\kappa^i(c))\). So \(e_0,\dots,e_m\) are central projections with the sum \(1\).

For a unitary \(v\in N\) let \(v_0=1\) and \(v_j=v\,\kappa(v_{j-1})\), and let \(w=\sum_{j=0}^me_jv_j\). This element is unitary. For \(1\le j\le m\) we have \(e_j\le\kappa(e_{j-1})\), and so \(e_j\kappa(w)=e_j\kappa(v_{j-1})\) and \(e_jw\,\kappa(w)^*=e_jv_j\kappa(v_{j-1})^*=e_jv\). Hence \((1-c)\,w\,\kappa(w)^*=(1-c)v\). Let \(u=v\,\kappa(w)w^*\). Then \(v=u\,w\,\kappa(w)^*\) and \((1-c)u=1-c\). So \((u-1)^*(u-1)\le4c\) and \(u\in V\).

For \(\psi\in N_*\) we have \(\|\psi\circ\Ad w-\psi\|\le\sum_{j=0}^m\|\psi\circ\Ad v_j-\psi\|\). Since \(\Ad v_j=\Ad v\circ\kappa\circ\Ad v_{j-1}\circ\kappa^{-1}\), all \(\Ad v_j\) with \(j\le m\) are near to \(\id\) if \(\Ad v\) is sufficiently near to \(\id\), and \(m\) does not depend on \(v\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:C}}]
The group \(\cG=\cInt(N)\) is a closed normal subgroup of \(\Aut(N)\), and its elements are the identity on \(Z(N)\). Let \(P=U(N)\rtimes\cG\) with the product \((u,\alpha)(v,\beta)=(u\alpha(v),\alpha\beta)\). This Polish group acts continuously on the subspace \(X=\cG\kappa_1\) of \(\Aut(N)\) by
\[
(u,\alpha)\kappa=\Ad u\circ\alpha\kappa\alpha^{-1}.
\]
All elements of \(X\) agree with \(\kappa_1\) on \(Z(N)\). Let \(\kappa\in X\), let \(V\) and \(\cV\) be neighbourhoods of \(1\) and \(\id\), and let \(\cW\) be as in Lemma~\ref{l:coboundary}. Since \(\Int(N)\) is dense in \(\cG\), the automorphisms \(\Ad v\circ\kappa\) with \(\Ad v\in\cW\) are dense in the neighbourhood \((\cW\cap\cG)\kappa\) of \(\kappa\) in \(X\). For \(v=u\,w\,\kappa(w)^*\) we have \(\Ad v\circ\kappa=\Ad u\circ\Ad w\circ\kappa\circ\Ad w^{-1}=(u,\Ad w)\kappa\). So the closure of \((V\times(\cV\cap\cG))\kappa\) is a neighbourhood of \(\kappa\). By Theorem~\ref{t:orbits} the orbit of \(\kappa_1\) is closed. It contains all \(\Ad u\circ\kappa_1\), and they are dense in \(X\). So it contains \(\kappa_2\).
\end{proof}

\subsection{Krieger's theorem}\label{sec:kriegerproof}

We prove Corollary~\ref{cor:D}. Let \(M\) be a factor of type \(\III_0\) with separable predual. Its flow of weights is an ergodic flow on a standard measure space for which every orbit is a null set. We use the following facts.

\begin{enumerate}[label=\textup{(\roman*)}]
\item \cite[Theorem~5.3.1]{Con73}, \cite[Theorem~II.3.4 and Corollary~II.6.4]{CT77}, in this form \cite[Lemma~3.7 and Theorem~6.3]{Phi84}; see also \cite[Sections~4.6 and~4.7]{CP}. By the theorem of Ambrose and Kakutani, which Kubo \cite{Kub69} and Krengel \cite{Kre69} extended to flows that only preserve the null sets, the flow of weights is the flow built under a function \(f\ge\delta>0\) with the base \((Y,T)\), where \(T\) is an ergodic transformation of a standard measure space \(Y\) without atoms. For every such representation there are a von Neumann algebra \(N\) of type \(\II_\infty\) with the centre \(L^\infty(Y)\), an automorphism \(\kappa\) of \(N\) that acts on the centre by \(T\), and a faithful normal semifinite trace \(\tau\) on \(N\) with \(\tau\circ\kappa=\tau(\ee^{-f}\,\cdot\,)\), such that \(M\) is isomorphic to \(N\rtimes_\kappa\ZZ\). The flow of weights of \(N\rtimes_\kappa\ZZ\) is the flow under \(f\) with the base \((Y,T)\) in the canonical way, and the isomorphism can be chosen such that it carries the given representation of the flow of weights of \(M\) into this one. If \(M\) is injective, then so is \(N\).
\item \cite{Con76} An injective von Neumann algebra of type \(\II_\infty\) with separable predual and the centre \(Z\) is isomorphic to \(Z\vnt R_{0,1}\) with \(R_{0,1}=R\vnt B(\ell^2)\), by an isomorphism that is the identity on \(Z\). There is a flow \(\vartheta\) on \(R_{0,1}\) that multiplies the trace by \(\ee^{-s}\) (Takesaki, see \cite[p.~386]{Con75}). So any two faithful normal semifinite traces on \(Z\vnt R_{0,1}\) are carried into each other by an automorphism \(F\mapsto\vartheta_{g(\cdot)}(F(\cdot))\) that is the identity on \(Z\).
\item An automorphism of an injective algebra \(N\) as in (ii) is a limit of inner automorphisms if and only if it is the identity on the centre and preserves one faithful normal semifinite trace; then it preserves all of them. For the factor \(R_{0,1}\) this is due to Connes \cite[proof of Corollary~6]{Con75}. In general an automorphism that is the identity on \(Z\) is a measurable family of automorphisms of \(R_{0,1}\), and unitary elements that approximate them can be chosen measurably. A direct proof is in \cite[Section~2.3]{HF}.
\item \cite[Theorem~III.5.1]{CT77} Let \(\kappa\) be an automorphism of a von Neumann algebra \(N\) with a faithful normal semifinite trace \(\tau\) for which \(\tau\circ\kappa\le\lambda\tau\) with \(\lambda<1\). Then every unitary element of \(N\) is of the form \(v^*\kappa(v)\) with a unitary \(v\in N\).
\end{enumerate}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:D}}]
We represent the flow of weights of \(M_2\) as in (i), and that of \(M_1\) by means of \(\chi\) in the same way, with the same \(Y\), \(T\) and \(f\). So \(M_j\cong N_j\rtimes_{\kappa_j}\ZZ\), \(j=1,2\), where \(N_1\) and \(N_2\) have the same centre \(L^\infty(Y)\), \(\kappa_1\) and \(\kappa_2\) agree on it, and \(\tau_j\circ\kappa_j=\tau_j(\ee^{-f}\,\cdot\,)\). It is enough to find an isomorphism \(\Psi\) of \(N_1\) onto \(N_2\) that is the identity on \(L^\infty(Y)\), with \(\Psi\kappa_1=\kappa_2\Psi\) and \(\tau_2\circ\Psi=\tau_1\). For then \(\Psi\) extends to an isomorphism of \(N_1\rtimes_{\kappa_1}\ZZ\) onto \(N_2\rtimes_{\kappa_2}\ZZ\), and this induces the given isomorphism of the flows of weights.

By (ii) there is an isomorphism \(\Phi\) of \(N_1\) onto \(N_2\) that is the identity on \(L^\infty(Y)\), with \(\tau_2\circ\Phi=\tau_1\). Let \(\kappa=\Phi\kappa_1\Phi^{-1}\). The automorphisms \(\kappa\) and \(\kappa_2\) of \(N_2\) agree on the centre, and \(\tau_2\circ\kappa=\tau_2(\ee^{-f}\,\cdot\,)=\tau_2\circ\kappa_2\). So \(\kappa_2\kappa^{-1}\) is the identity on the centre and preserves \(\tau_2\), and by (iii) it belongs to \(\cInt(N_2)\). Since \(T\) is ergodic and \(Y\) has no atoms, all powers \(\kappa^n\), \(n\ge1\), are free on the centre. By Theorem~\ref{thm:C}
\[
\kappa_2=\Ad u\circ\kappa',\qquad\kappa'=\beta\kappa\beta^{-1},
\]
with a unitary \(u\in N_2\) and \(\beta\in\cInt(N_2)\). By (iii) \(\beta\) preserves \(\tau_2\) and the centre. So \(\tau_2\circ\kappa'=\tau_2(\ee^{-f}\,\cdot\,)\le\ee^{-\delta}\tau_2\), and by (iv) \(u=v^*\kappa'(v)\) with a unitary \(v\in N_2\). Hence \(\kappa_2=\Ad v^*\circ\kappa'\circ\Ad v\), and \(\Psi=\Ad v^*\circ\beta\Phi\) has the required properties.
\end{proof}

For the types \(\III_\lambda\), \(0<\lambda\le1\), there is only one injective factor of each type with separable predual by theorems of Connes \cite{Con76} and Haagerup \cite{Haa87}. A fuller account of the facts (i) to (iv), with proofs, and of the consequences of Theorem~\ref{thm:A} is in our books \cite{CP,HF}.

\end{document}